\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{accent}{HTML}{096861}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={The maximum edge-sum peripherality of bipartite graphs},pdfauthor={Daniel Cahill}}
\newtheorem{theorem}{Theorem}

\newcommand{\espr}{\operatorname{espr}}
\newcommand{\ind}[1]{\left[#1\right]}
\title{The maximum edge-sum peripherality of bipartite graphs}
\author{Daniel Cahill\\Independent researcher\\
\href{https://orcid.org/0009-0009-0829-9389}{ORCID: 0009-0009-0829-9389} \quad
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $M_n$ denote the maximum edge-sum peripherality of an $n$-vertex
bipartite graph. We prove that $0\le n^4/8-M_n\le n^2$, answering
Conjecture~4.1 of Tang. The upper bound applies without a diameter or
connectivity restriction. The proof uses a four-position metric comparison,
exact counting with repeated vertex labels, and a complement expansion
whose deficits are sums of squares.
\end{abstract}

\section{Statement}
For vertices $u,x$ of a finite simple graph, let
\[
 n_G(x,u)=\#\{y:d(y,x)<d(y,u)\}.
\]
The edge-sum peripherality considered by Geneson and Tsai~\cite{gt}
and Tang~\cite{tang} is
\[
 \espr(G)=\sum_{uv\in E(G)}\sum_{x\in V(G)\setminus\{u,v\}}
        (n_G(x,u)+n_G(x,v)).
\]
Every unordered edge appears once. We take distances between different
components to be infinite, with a strict comparison of two infinite
distances false. This extends the connected-graph definition without
altering it there. Tang~\cite[Conjecture 4.1]{tang} asks whether the
maximum over bipartite graphs is $n^4/8-O(n^2)$. His Lemma~4.1 and
Theorem~4.4 establish an upper bound under diameter at most three,
using neighborhood exchanges and Jensen's inequality. We prove the
unrestricted upper bound.

\begin{theorem}\label{main}
For every $n\ge1$, the maximum $M_n$ of $\espr(G)$ over all simple
bipartite graphs on $n$ vertices satisfies
\[
 0\le \frac{n^4}{8}-M_n\le n^2 .
\]
For $n\ge2$, the same conclusion holds if the maximization is restricted
to connected graphs. In fact, for every bipartite graph with $m$ edges,
\[
 \espr(G)\le \frac{n^4}{8}-2m.
\]
\end{theorem}

\section{Four positions and the diagonal correction}
Fix a bipartition $A\sqcup B$, with $a=|A|$, $b=|B|$. If $m=0$ the
upper bound is immediate. Otherwise both parts are nonempty. Define a
modified distance $D(x,y)=d(x,y)$ for distinct base vertices and
$D(x,x)=2$. In what follows the occurrences of a vertex in four
positions are treated as different formal copies. For any distinct
positions the modified distance is positive, of the appropriate
bipartite parity when finite, and equals one exactly for a base edge.
The triangle inequality holds also for repeated labels: in the only
new nontrivial case the diagonal distance two is at most the sum of
two positive distances. The usual infinity convention remains valid.

Write
\[
 F=\sum_{uv\in E(G),\ u\in A,v\in B}\sum_{x,y\in V(G)}
    (\ind{D(y,x)<D(y,u)}+\ind{D(y,x)<D(y,v)}).
\]
For a fixed edge $uv$ and $x\notin\{u,v\}$, only the rows
$y=x,u,v$ differ from the literal score. At $y=x$ one success is
lost for each endpoint at distance at most two from $x$; at $y=u$
or $v$ a success is gained exactly when $x$ is adjacent to that
endpoint. Thus the loss is the number of endpoints at distance
two from $x$. This is at most one by parity, and zero outside the
component containing $uv$.

The two new rows $x=u,v$ contribute in total the size $s$ of that
component. Indeed the contributions are $n_G(u,v)$ and $n_G(v,u)$:
the modified comparison merely exchanges the success at $y=u$
with the one at $y=v$, or vice versa, and distances to adjacent
opposite-side endpoints cannot tie inside their component. Outside,
both distances are infinite. There are at most $s-2$ losses in the
old rows. Hence
\begin{equation}\label{correction}
 \espr(G)\le F-2m.
\end{equation}

\section{A local metric bound}
For four distinct positions carrying base labels, consider the score
$S$ obtained by summing, over every position edge $UV$ with remaining
positions $X,Y$, the four comparisons
\[
 \ind{D(Y,X)<D(Y,U)}+\ind{D(Y,X)<D(Y,V)}
 +\ind{D(X,Y)<D(X,U)}+\ind{D(X,Y)<D(X,V)}.
\]
Positions with equal base labels remain distinct. The following table
lists upper bounds, according to their bipartition and adjacency graph.
\[
\begin{array}{c|c|c}
\text{split}&\text{edges}&\text{bound on }S\\\hline
2+2&0,1,2\text{ adjacent},2\text{ disjoint},3,4&0,4,2,8,6,8\\
3+1&0,1,2,3&0,4,2,0
\end{array}
\]
A $4+0$ split has zero score. An individual edge contributes at most
four, giving the trivial entries. For the complete $2+2$ graph each
edge contributes two: the complementary edge has distance one,
and each ordering of its endpoints sees distances one and two.
For the three-edge $2+2$ graph (a path), the sole missing cross
pair has distance three, the same-side pairs distance two; the
central edge contributes zero and each of the two outer edges
contributes three.

For two adjacent edges in either split, let $c$ be the common
endpoint, $u,v$ the two leaves, and $z$ the fourth position.
When the comparison is rooted at the other leaf, its distance to
$c$ is one, its distance to the chosen leaf two, and its distance
to $z$ at least two; no success results. The remaining comparisons
use $\alpha=D(z,u)$, $\beta=D(z,v)$ and $\gamma=D(z,c)$.
If $z$ is disconnected, all are infinite. Otherwise
$\gamma\le\min(\alpha,\beta)+1$, and $\alpha,\beta$ have the
same parity. If equal, neither comparison between them is strict,
and the two comparisons with $\gamma$ give at most two successes.
If unequal, the larger is at least two more than the smaller,
so it is greater than $\gamma$ and can give no successes.
The smaller can give at most two. This yields the common bound
two. Finally in a three-edge $3+1$ star all same-side leaf distances
are two, which cannot be strictly smaller than either relevant
distance one or two. All arguments apply also to repeated base
labels, by the properties of $D$ proved above.

\section{Exact position counts and matrix moments}
All sums below are over ordered tuples with independent positions,
including repetitions. Denote the sum of the local scores over
two positions from each part by $\Sigma_{22}$; over three from
$A$ and one from $B$ by $\Sigma_{31}$, and the reverse by $\Sigma_{13}$.
Each summand in $F$ with $x,y$ on opposite sides occurs four times
in $\Sigma_{22}$ (choose the slots of $u$ and $v$). A summand with
$x,y$ both in a part occurs six times in the corresponding sum
(choose the endpoint slot and then order the remaining two positions).
Thus, as an identity of positional sums,
\begin{equation}\label{averaging}
 12F=3\Sigma_{22}+2\Sigma_{31}+2\Sigma_{13}.
\end{equation}
This counting uses positions rather than unordered vertex sets, so
coincident base labels do not change the factors.

Let $E=(e_{uv})$ be the zero-one cross-edge matrix, with row degrees
$r_u$, column degrees $c_v$, and total $m$. Let
\[
 P_e=\sum_{u,v}e_{uv}r_uc_v,\qquad
 Q_e=\sum_{u,u',v,v'}e_{uv}e_{uv'}e_{u'v}e_{u'v'}.
\]
For a $2+2$ tuple with bits $\alpha,\beta,\gamma,\delta$ in row-major
order, the local bound is the following multilinear polynomial,
as verified by the sixteen bit patterns in the table:
\[
 4(\alpha+\beta+\gamma+\delta)
 -6(\alpha\beta+\alpha\gamma+\beta\delta+\gamma\delta)
 +6(\alpha\beta\gamma+\alpha\beta\delta+\alpha\gamma\delta+
       \beta\gamma\delta)-8\alpha\beta\gamma\delta.
\]
The corresponding polynomial for $3+1$ is
$4(\alpha+\beta+\gamma)-6(\alpha\beta+\alpha\gamma+\beta\gamma)
+6\alpha\beta\gamma$.
Summing gives the raw moment bounds
\begin{align*}
 \Sigma_{22}&\le16abm-12\left(a\sum_u r_u^2+b\sum_v c_v^2\right)
          +24P_e-8Q_e,\\
 \Sigma_{31}&\le12a^2m-18a\sum_v c_v^2+6\sum_v c_v^3,\\
 \Sigma_{13}&\le12b^2m-18b\sum_u r_u^2+6\sum_u r_u^3.
\end{align*}
For example, the single-bit terms sum to $4abm$ before their
coefficient; the four adjacent pairs give two occurrences each
of $a\sum r_u^2$ and $b\sum c_v^2$; each triple sums to $P_e$.
The $3+1$ expressions follow by summing the products conditional
on the vertex in the singleton part. These identities are finite
algebraic expansions.

\section{Complement expansion}
Let $f_{uv}=1-e_{uv}$, with missing-edge count $M$, row degrees
$d_u$, and column degrees $h_v$. Put
\[
 P=\sum_{u,v}f_{uv}d_uh_v,\qquad
 Q=\sum_{u,u',v,v'}f_{uv}f_{uv'}f_{u'v}f_{u'v'}.
\]
Since $r_u=b-d_u$, $c_v=a-h_v$, and $m=ab-M$, direct expansion
of the moment bounds in \eqref{averaging} yields
\begin{align}
 F\le{}&2a^2b^2+M(a-b)^2+2M^2-a\sum_u d_u^2-b\sum_v h_v^2\notag\\
       &-\sum_{u,v}f_{uv}(d_u-h_v)^2-2Q.\label{master}
\end{align}
For clarity, the cross moment expansion uses
\begin{align*}
 P_e&=a^2b^2-3abM+a\sum_u d_u^2+b\sum_v h_v^2+M^2-P,\\
 Q_e&=a^2b^2-4abM+2a\sum_u d_u^2+2b\sum_v h_v^2+2M^2-4P+Q.
\end{align*}
In the last identity the four single factors count $abM$ each,
the adjacent pairs yield the two row and two column moment terms,
the disjoint pairs yield $M^2$ each, and the triples yield $P$
each. These identities and $\sum f_{uv}(d_u-h_v)^2=
\sum_u d_u^3+\sum_v h_v^3-2P$ give \eqref{master}.

All deficits have the required signs: the squared differences,
$Q$, and
\[
 a\sum_u d_u^2-M^2
   =\frac12\sum_{u,u'}(d_u-d_{u'})^2,
 \qquad b\sum_v h_v^2-M^2
   =\frac12\sum_{v,v'}(h_v-h_{v'})^2
\]
are nonnegative. With $M\le ab$ we obtain
\[
 F\le2a^2b^2+ab(a-b)^2=ab(a^2+b^2)\le\frac{(a+b)^4}{8},
\]
where the final gap equals $(a-b)^4/8$. Equation~\eqref{correction}
then proves the claimed upper bound.

\section{Lower bound and conclusion}
The complete-bipartite computation of Geneson and Tsai~\cite[Theorem 6.4 and Corollaries 6.5--6.6]{gt}
gives $\espr(K_{a,b})=ab(2ab-2)$. To see this directly, for each edge
$uv$, every $x\in A\setminus\{u\}$ contributes $1+b$, and every
$x\in B\setminus\{v\}$ contributes $1+a$. Their sum is $2ab-2$.
Choose $a=\lfloor n/2\rfloor$, $b=\lceil n/2\rceil$. For even
$n$ the gap between $n^4/8$ and this score is $n^2/2$; for odd
$n$ it is $(6n^2-5)/8$. These are at most $n^2$.
For $n=1$ the score is zero. The balanced complete bipartite graph
is connected when $n\ge2$, and the upper bound applies to all
bipartite graphs, so both versions of Theorem~\ref{main} follow.
No claim of a unique finite extremizer is needed.

\newpage
\section*{Proof verification}
The accompanying Lean~4 formalization uses actual finite simple graphs,
unordered edges and extended graph distances from Mathlib. The endpoint
\texttt{Tang.original} is the denominator-free assertion
\[
 n^4-8n^2\le 8M_n\le n^4
\]
for every natural $n$, with a lemma identifying the actual finite maximum
as attained by a bipartite graph. The endpoint
\texttt{Tang.original\_connected} gives the same assertion when the
maximum is taken over connected bipartite graphs, for every $n\ge2$.
The stronger upper bound $8\espr(G)+16|E(G)|\le n^4$ is
\texttt{Tang.upper\_strong}. The local tables include repeated base
vertex labels; the diagonal correction is separately proved.

The pinned Lean version is 4.19.0 and the Mathlib revision is
\begin{center}
\small\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}
\end{center}
The source-only clean project build completed successfully at trust zero;
the 15 source modules and root import were checked, and all 213
explicit axiom audit entries use only the standard axioms of Lean
or none. The optional exact arithmetic diagnostic enumerates all
74,963 binary bipartite matrices with both part sizes at most four,
including empty parts and disconnected graphs. It confirms the score
and complement bounds in these finite cases, but is not used by the
kernel proof.

\section*{AI-use disclosure}
This research was directed by Daniel Cahill. AI assistance was used
in developing and checking the proof, preparing the manuscript and
implementing the accompanying formalization.

\end{document}